\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{9e6fe2e8016b46224fdeb14a17543dd4dd4a1c8b13b92845a8593fab6e43ed60}

\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Pp}{\mathcal P}
\newcommand{\Ss}{\mathcal S}
\newcommand{\nr}[1]{\lvert#1\rvert}
\newcommand{\cj}[1]{\overline{#1}}
\DeclareMathOperator{\Rea}{Re}

\title{Unitary Euler products whose central partial products have no nonzero limit}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Central partial products of unitary Euler products}

\hypersetup{
  pdftitle={Unitary Euler products whose central partial products have no nonzero limit},
  pdfauthor={Yifeng Li},
  pdfsubject={For every finite field F\_q we give unitary 4 x 4 matrices M(v) at the places v of the rational function field whose Euler product is (1-q\textasciicircum(3/4-s))(1-q\textasciicircum(1/4-s)) for Re s > 1, whose square product is holomorphic and nonzero on Re s > 1/2, and whose central partial products multiplied by any power of log x tend to 0. We give diagonal unitary 5 x 5 matrices at the primes, with distinct eigenvalues, whose Euler product is a primitive function of degree 5 in the Selberg class and whose central partial products have no nonzero limit after any power of log x. Both statements are proved in Lean 4.},
  pdfkeywords={Euler products, partial Euler products, deep Riemann hypothesis, Selberg class, rational function fields, unitary matrices, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
For every finite field $\mathbb F_q$ we give unitary $4\times4$ matrices at the places of the
rational function field whose Euler product is $(1-q^{3/4-s})(1-q^{1/4-s})$ for $\Rea s>1$, whose
square product is holomorphic and nonzero on $\Rea s>1/2$, and whose central partial products
multiplied by any power of $\log x$ tend to $0$. We give diagonal unitary $5\times5$
matrices at the primes, with distinct eigenvalues, whose Euler product is a primitive function of
degree $5$ in the Selberg class and whose central partial products have no nonzero limit after any
power of $\log x$. Both statements are proved in Lean~4.
\end{abstract}


This note registers the two theorems of batch \texttt{B0111} of \cite{clarelab2026math}. They
concern the products of the local factors $\det(1-M(v)q_v^{-1/2})^{-1}$ of an Euler product at the
centre of its critical strip. Each theorem below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

For $z>0$ and $w\in\C$ we write $z^w=\exp(w\log z)$. Let $(c_v)_{v\in W}$ be complex numbers indexed
by a countable set $W$. The product $\prod_{v\in W}c_v$ \emph{converges unconditionally} to
$c\in\C$ if the products $\prod_{v\in F}c_v$ over the finite sets $F\subseteq W$ tend to $c$ along
the finite subsets of $W$ ordered by inclusion.

\emph{Rational function fields.} Let $K$ be a finite field with $q$ elements, $\Pp$ the set of
monic irreducible polynomials in $K[T]$ and $V=\Pp\cup\{\infty\}$. For $v\in\Pp$ let $\deg v$ be the
degree of $v$, let $\deg\infty=1$, and let $q_v=q^{\deg v}$. For $W\subseteq V$ and complex square
matrices $M(v)$, $v\in W$, and real $x$ put
\[
  E_M(x)=\prod_{v\in W,\ q_v\le x}\det\bigl(1-q_v^{-1/2}M(v)\bigr)^{-1}.
\]

\begin{theorem}[Unitary Euler products of degree $4$ over every rational function field whose central partial products tend to $0$]\label{thm:ff}
Let $K$, $q$, $\Pp$ and $V$ be as above and $L(s)=(1-q^{3/4-s})(1-q^{1/4-s})$ for $s\in\C$. For
$W=V$, and also for $W=\Pp$, there are unitary $4\times4$ complex matrices $M(v)$, $v\in W$, with
the following properties.
\begin{enumerate}
\item For every $s\in\C$ with $\Rea s>1$ the product $\prod_{v\in W}\det(1-q_v^{-s}M(v))^{-1}$
  converges unconditionally to $L(s)$.
\item $q^sL(s)=q^{1-s}L(1-s)$ for every $s\in\C$.
\item There is a function $L_2$, holomorphic on $\{s:\Rea s>1/2\}$, such that for every $s$ with
  $\Rea s>1/2$ the product $\prod_{v\in W}\det(1-q_v^{-s}M(v)^2)^{-1}$ converges unconditionally
  to $L_2(s)$ and $L_2(s)\ne0$.
\item For every real $x\ge q$, with $N=\lfloor\log x/\log q\rfloor$,
  \[
    \nr{E_M(x)}\le\exp\Bigl(61-\frac{q^{N/4}}{N}\Bigr).
  \]
\item For every $r\in\C$, $(\log x)^rE_M(x)\to0$ as $x\to\infty$.
\end{enumerate}
\end{theorem}

\emph{The Selberg class.} Arithmetic functions are maps $a\colon\N\to\C$ with $a(0)=0$; $a\ast b$
is the Dirichlet convolution and $\varepsilon$, with $\varepsilon(1)=1$ and $\varepsilon(n)=0$ for
$n\ne1$, its unit. A \emph{gamma datum} $G$ consists of $Q>0$, $k\in\N$, reals $\lambda_j>0$ and
complex $\mu_j$ with $\Rea\mu_j\ge0$ for $j<k$, and $\omega\in\C$ with $\nr\omega=1$; put
$\gamma_G(s)=Q^s\prod_{j<k}\Gamma(\lambda_js+\mu_j)$ and call $2\sum_{j<k}\lambda_j$ the degree of
$G$. For $m\in\N$ and $g\colon\C\to\C$, the function $a$ \emph{has the functional equation}
$(G,m,g)$ if $g$ is entire, there are $C\in\mathbb R$ and $e\in\N$ with
$\nr{g(s)}\le\exp(C(1+\nr s)^e)$ for all $s$, for $\Rea s>1$ the series $\sum_{n\ge1}a(n)n^{-s}$
converges absolutely to $g(s)/(s-1)^m$, and for $0<\Rea s<1$, with
$\Phi(s)=\gamma_G(s)\,g(s)/(s-1)^m$,
\[
  \Phi(s)=\omega\,\cj{\Phi(1-\cj s)}.
\]
The \emph{Selberg class} $\Ss$ consists of the $a$ with $a(1)=1$ such that for every $\epsilon>0$
some $C$ has $\nr{a(n)}\le Cn^\epsilon$ for all $n$; such that there are $\theta<1/2$, $C\in\mathbb
R$ and $b(p,j)\in\C$ for primes $p$ and $j\ge1$ with $\nr{b(p,j)}\le Cp^{j\theta}$ and, for
$\Rea s>1$, the series $\sum_{p,\,j\ge1}b(p,j)p^{-js}$ converges
absolutely and
\[
  \sum_{n\ge1}a(n)n^{-s}=\exp\Bigl(\sum_{p,\,j\ge1}b(p,j)p^{-js}\Bigr);
\]
and such that $a$ has the functional equation $(G,m,g)$ for some $G$, $m$ and $g$. An $a\in\Ss$ is
\emph{primitive} if $a\ne\varepsilon$ and $a=b\ast c$ with $b,c\in\Ss$ implies $b=\varepsilon$ or
$c=\varepsilon$.

For complex $d\times d$ matrices $M(p)$, $p$ prime, let $a_M$ be the arithmetic function with
$a_M(n)=\prod_{p^k\parallel n}c_{p,k}$ for $n\ge1$, where
$\sum_{k\ge0}c_{p,k}X^k=\det(1-XM(p))^{-1}$ in $\C[[X]]$, and for real $x$ let
$E_M(x)=\prod_{p\le x}\det(1-p^{-1/2}M(p))^{-1}$, the product over the primes $p\le x$.

\begin{theorem}[A primitive function of degree $5$ in the Selberg class with unitary local factors whose central partial Euler products have no nonzero limit after any power of $\log x$]\label{thm:q}
There are diagonal unitary $5\times5$ complex matrices $M(p)$, $p$ prime, each with five distinct
diagonal entries, such that $a_M$ is a primitive element of $\Ss$, $a_M$ has the functional
equation $(G,0,g)$ for a gamma datum $G$ of degree $5$ and some $g$,
$\sum_p\nr{a_M(p)}^2/p<\infty$, and for all $r\in\C$ and $C\in\C\setminus\{0\}$ the function
$(\log x)^rE_M(x)$ does not tend to $C$ as $x\to\infty$.
\end{theorem}

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:ff}.} Kaneko and Koyama \cite[Section~2, pp.~3--4]{KanekoKoyama} consider, over a
number field or a function field in one variable over a finite field, unitary matrices $M(v)$ at
the places $v$ whose Euler product $L(s,M)=\prod_{v<\infty}\det(1-M(v)q_v^{-s})^{-1}$ is
entire with a functional equation relating $s$ and $1-s$, and they do not presuppose that $M$ is a
representation. Part (A) of their Conjecture~2.1 (p.~4), the deep Riemann hypothesis, asks that
$(\log x)^mE_M(x)$ have a nonzero limit, where $m$ is the order of $L(s,M)$ at $s=1/2$, and their
Theorem~2.4 (p.~5) records, as a result of Kaneko, Koyama and Kurokawa, that Conjecture~2.1 is valid
in positive characteristic. \Cref{thm:ff} with $W=V$ gives over every rational function field
unitary $M(v)$ at all its places with $L(s,M)=L(s)$ for $\Rea s>1$ and the functional equation
(b), and by (e) the limit in (A) is $0$ for every $m$. For $q\ge5$, \cite[Theorem~1 and
Corollary~2]{SpanOfDilates} writes $(1-au+qu^2)/((1-u)(1-qu))$ with $4q<a^2\le q^2$ as an Euler
product over the places of $\mathbb F_q(t)$ whose local factors at the finite places are those of
split, inert or ramified places, and this function violates the Riemann hypothesis. New are
unitary local matrices of degree $4$ over every finite field, at all places and at the places of $K[T]$
alone, with the square product of (c), the bound (d) and the limit (e).

\emph{\Cref{thm:q}.} Koyama and Kurokawa \cite[Section~1, pp.~1--2]{KoyamaKurokawa} consider unitary
matrices $M(p)$ of one degree at the primes with $L(s,M)$ entire, a functional equation for
$s\leftrightarrow1-s$ and $L(1/2,M)\ne0$, do not suppose that $M$ is a representation, and state as
the deep Riemann hypothesis that $E_M(x)$ tends to $\sqrt2^{\,\delta(M)}L(1/2,M)$, where $\delta(M)$
is the order of the pole of $L(s,M^2)$ at $s=1$. For Euler products over a number field with local
roots of modulus at most $1$ that satisfy his second moment hypothesis, Conrad \cite[Corollary~4.11
and Theorem~5.3, p.~10]{Conrad} shows that partial Euler products asymptotic to $C(\log x)^{-r}$
with $C\ne0$ force $L(s)$ to extend to a holomorphic nonvanishing function on $\Rea s>1/2$. Gu and
Iskander \cite[Theorems~1.3 and~6.8, pp.~2 and~22]{GuIskander} give, in every integer degree
$d\ge5$, primitive entire functions of the Selberg class with Euler products
$\prod_p\prod_{j=1}^d(1-\alpha_{p,j}p^{-s})^{-1}$, $\nr{\alpha_{p,j}}=1$ and
$\alpha_{p,j}\ne\alpha_{p,j'}$ for $j\ne j'$, that have infinitely many zeros in $b<\Rea s<1$ for
every $b<1-1/d-1/(100d(d-1))$; the matrices of \cref{thm:q} are taken from their Lean
formalisation. New is a primitive function of this kind of degree $5$, with
$\sum_p\nr{a_M(p)}^2/p$ finite, whose central partial products have no nonzero limit after
multiplication by any power of $\log x$.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directory \path{batches/B0111} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0111}{\texttt{\rev}}, the commit at which
the batch was last changed. The file \path{batches/B0111/B0111/Statements/Main.lean} defines the
local factor $\det(1-N^{-s}M)^{-1}$ as \texttt{B0111.localFactor}, the two products $E_M$ as
\texttt{B0111.partialEulerProduct} and \texttt{B0111.primeCentralPartialProduct}, the function
$a_M$ as \texttt{B0111.matrixEulerCoeff}, and the statements of \cref{thm:ff,thm:q} as the
propositions \texttt{B0111.Statements.DeepRiemannHypothesisFailsOverRationalFunctionFields} and
\texttt{B0111.Statements.DeepRiemannHypothesisFailsOverRationals}. The directory
\path{batches/B0111/B0072} holds unchanged copies of the files of batch \texttt{B0072} that these
import: \path{B0072/Statements/Main.lean} defines gamma data, the functional equation, the Selberg
class and primitivity as \texttt{B0072.GammaFactor}, \texttt{B0072.HasFunctionalEquation},
\texttt{B0072.SelbergClass} and \texttt{B0072.IsPrimitive}, and \path{B0072/Basic.lean} the degree
as \texttt{B0072.GammaFactor.degree}. The file \path{batches/B0111/B0111/Verify.lean} proves the two
propositions as the theorems \texttt{B0111.R0258} and \texttt{B0111.R0259} and prints their axioms.
The directory \path{batches/B0111/vendor} holds the Lean libraries on which the proofs depend,
as \path{batches/B0111/NOTICE} lists them: \texttt{Arithmetic} from
\url{https://github.com/lsernau/abc-lean}, and \texttt{PrimeNumberTheoremAnd} and
\texttt{SelbergOrthogonality} from \url{https://github.com/FireflySentinel/selberg-class-counterexamples},
the Lean formalisation of \cite{GuIskander}, whose \texttt{PrimeNumberTheoremAnd} is adapted from
\url{https://github.com/AlexKontorovich/PrimeNumberTheoremAnd}. The batch is built with Lean~4 version~4.36.0 and
Mathlib at commit \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}